\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{enumitem}
\usepackage{xcolor}
\definecolor{ink}{RGB}{17,66,107}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink,
  pdftitle={The range of the fundamental group for II1 factors and orbit relations},
  pdfauthor={Xuyang Peng}]{hyperref}
\usepackage{bookmark}
\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\N}{\mathbb N}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\II}{\mathrm{II}}
\newcommand{\F}{\mathcal F}
\newcommand{\Rel}{\mathcal R}
\newcommand{\Hil}{\mathcal H}
\newcommand{\B}{\mathcal B}
\newcommand{\EE}{\mathcal E}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Act}{\curvearrowright}
\newcommand{\vot}{\mathbin{\bar\otimes}}
\newcommand{\iso}{\simeq}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\Ad}{\operatorname{Ad}}
\newcommand{\SL}{\operatorname{SL}}
\newcommand{\Linf}{L^\infty}
\newcommand{\cent}{\mathcal Z}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\hx}{\href{https://hexagonmath.org/2611.00869v1}{Hexagon 2611.00869v1}}
\setlist{itemsep=2pt,topsep=5pt}
\title{\vspace{-1.2cm}The range of the fundamental group for\\
  $\II_1$ factors and orbit relations}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle
\begin{abstract}
We prove that the fundamental groups of separable $\II_1$ factors are exactly the Polishable Borel subgroups of the positive reals. The same characterization holds for ergodic probability measure preserving equivalence relations with countable classes. One countable group suffices for both realizations simultaneously, by free ergodic actions. In a Borel family of actions, we prescribe all amplification parameters between pairs of factors and between their orbit relations by an isometry test on Hilbertian spaces. At every fixed fundamental group, isomorphism of arbitrary separable $\II_1$ factors reduces Borelly to stable isomorphism within the family. For each fixed $a>0$ different from one, membership of $a$ in the fundamental group is complete analytic, even along a family with only two possible fundamental groups, both countable.
\end{abstract}

\section{Introduction}

The fundamental group of a $\II_1$ factor $M$ records the scales at which $M$ reproduces itself. With the normalized trace on $M$ and the usual unnormalized trace on $\B(\ell^2)$, let $M^a$ denote a corner of trace $a$ in $M\vot\B(\ell^2)$. Then
\[
                 \F(M)=\{a>0:M\cong M^a\}.
\]
Murray and von Neumann introduced this invariant in \cite{MvN}. For a $\II_1$ relation $\Rel$, i.e.\ an ergodic probability measure preserving (pmp) equivalence relation with countable classes on a nonatomic standard probability space, define $\F(\Rel)$ similarly. To form $\Rel^a$, stabilize by the full relation on a countably infinite set with counting measure, restrict to a set of mass $a$, and normalize.

A subgroup of $\R_{>0}$ is \emph{Polishable} if it has a Polish group topology generating the inherited Borel structure. We use multiplication on $\R_{>0}$. Popa and Vaes proved that both kinds of fundamental groups are Borel and Polishable \cite[Proposition 2.1]{PV1}. They questioned whether these conditions suffice \cite[Remark 2.2]{PV1}. Vaes asked for an intrinsic description of the range for factors \cite[Problem I, p.~1641]{VaesICM}. The two range questions are stated together in \cite[p.~6]{PopaList}.

\begin{mainthm}\label{th:main}
There is a countable group $\Delta$ such that, for every subgroup $H\leq\R_{>0}$, the following conditions are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $H$ is Borel and Polishable.
\item $H=\F(M)$ for a separable $\II_1$ factor $M$.
\item $H=\F(\Rel)$ for a $\II_1$ relation $\Rel$.
\item There is a free ergodic pmp action $\Delta\Act U$ with orbit relation $\Rel$ and
\[
             \F(\Rel)=\F(\Linf(U)\rtimes\Delta)=H.
\]
Every $\Rel^b$, $b>0$, also admits a free pmp presentation by $\Delta$.
\end{enumerate}
The action in \textup{(iv)} can be chosen so that every isomorphism between amplifications of $L(\Rel)$ carries the amplified canonical Cartans onto one another up to unitary conjugacy.
\end{mainthm}

We work with separable preduals, normal $*$-isomorphisms and standard measure spaces modulo null sets. We use $\N=\{0,1,\ldots\}$. Write $L(\Rel)$ for the untwisted algebra of $\Rel$. For a free pmp action with orbit relation $\Rel$, this is the group measure space algebra with its canonical Cartan subalgebra. Stabilizing the relation tensors the algebra with $\B(\ell^2)$ and the Cartan with the diagonal algebra. Restricting to a set takes the corner by its characteristic function, so $L(\Rel^a)\cong L(\Rel)^a$.

Necessity follows from the result of Popa and Vaes. In the factor case the continuous modulus of the automorphism group of the stabilization induces a continuous injection of its Polish quotient by the kernel into $\R_{>0}$. The image is Borel by Lusin--Souslin. The problem is to realize all the images allowed by this argument.

\subsection*{Previous constructions}
Popa and Vaes realized all countable subgroups and large families of uncountable subgroups, including examples of every Hausdorff dimension, by free ergodic actions of $\mathbb F_\infty$ \cite{PV1}. Their subsequent work \cite{PV2} treats other fixed groups. An important source of scales in these papers is the modulus of the centralizer of an infinite measure preserving action of an amenable group. Brothier and Vaes \cite{BV} realized groups from this class also for certain subfactor inclusions. Deprez \cite[Theorems 4.1, 8.1 and 8.2]{Deprez} transferred the range for relations to factors and developed realizations using centralizers for both commutative and noncommutative coefficients. Isono \cite[Corollary B]{Isono} proved closure of the factor range under products and countable intersections. For a given Cartan inclusion the factor and relation invariants can differ, as illustrated by \cite{SV,KS}. We compute both on the same untwisted inclusion.

The group $\Delta$ in Theorem~\ref{th:main} contains an infinite property~(T) subgroup. The question in \cite[Remark 2.2]{PV1} of realizing the full range by $\mathbb F_\infty$ remains separate.

\subsection*{Comparing different parameters}
A metric space is \emph{Hilbertian} if it embeds isometrically into a real Hilbert space. We use nonempty complete separable spaces and write $\iso$ for isometry onto. A Borel family of such spaces is given by the distance matrices of dense sequences, allowing repetitions. The space of these codes is standard Borel, for instance by the finite Gram matrix tests for Hilbertian distances. A Borel family of pmp actions of a countable group means a Borel map to the space of actions on the unit interval, with the weak topology on measure automorphisms.

\begin{mainthm}\label{th:transfer}
Let $T$ be a closed subgroup of $(\R,+)$, let $D\le T$ be countable dense, and let $Z$ be standard Borel. Suppose $(z,t)\mapsto V_{z,t}$ is a Borel family of Hilbertian spaces on $Z\times T$ satisfying
\begin{align}
 V_{z,t+d}&\iso V_{z,t} &&(d\in D),\label{eq:dense}\\
 V_{z,t}\iso V_{w,u}&\ \Longleftrightarrow\ V_{z,t+r}\iso V_{w,u+r}
       &&(r\in T).\label{eq:sim}
\end{align}
There is a Borel family of free ergodic pmp actions of the same group $\Delta$ as in Theorem~\ref{th:main}, with orbit relations $\Rel_z$ and factors $M_z=L(\Rel_z)$, such that
\begin{equation}\label{eq:scales}
 \{a>0:M_z\cong M_w^a\}
 =\{a>0:\Rel_z\cong\Rel_w^a\}
 =\{\exp s:s\in T,\ V_{z,0}\iso V_{w,s}\}.
\end{equation}
Every isomorphism between amplifications of these factors preserves the specified Cartans up to unitary conjugacy. All positive amplifications of the relations admit free pmp presentations by $\Delta$.
\end{mainthm}

For fixed $H$ this gives control of stable isomorphism, meaning isomorphism after some positive amplification. The next statement uses Borel reductions in the sense of descriptive set theory. A reduction preserves and reflects equivalence.

\begin{maincor}\label{cor:fixed}
For each $H$ as in Theorem~\ref{th:main}\textup{(i)}, there is a Borel family as above indexed by Hilbertian spaces $W$ such that
\[
 M_W\cong M_{W'}^a
 \ \Longleftrightarrow\
 \Rel_W\cong\Rel_{W'}^a
 \ \Longleftrightarrow\
 W\iso W'\ \text{and}\ a\in H.
\]
In particular, isomorphism of all separable $\II_1$ factors reduces Borelly to each of ordinary and stable isomorphism of the factors in this family, and likewise for the relations.
\end{maincor}

Two endpoint reductions in Corollary~\ref{cor:fixed} follow already from \cite[Theorems E and F and Sections 9--10]{Hex}. Its coding factors admit no proper mutual amplifications, giving $H=\{1\}$. Tensoring there with the hyperfinite $\II_1$ factor gives $H=\R_{>0}$ while retaining the isometry test, by the tensor product result of \cite[Section 9]{Hex}. For the relations one uses the corresponding orbit relations and, at the second endpoint, their products with the hyperfinite relation. The coding actions are conjugate for isometric inputs, and the hyperfinite relation absorbs every positive amplification. The converse follows from the factor test. Our construction treats every intermediate $H$ as well, with the group in \eqref{eq:Delta} fixed throughout.

The complexity of isomorphism on pairs of arbitrary factors was studied by Sasyk and T\"ornquist \cite{ST}. Fixing the second factor to be an amplification of the first gives a different test. Here ``complete analytic'' refers to subsets of standard Borel spaces under Borel many-one reductions.

\begin{mainthm}\label{th:hard}
For every $a>0$, $a\ne1$, each of the tests
\[
             a\in\F(\Rel_\sigma),\qquad a\in\F(L(\Rel_\sigma))
\]
is complete analytic on the space of free ergodic pmp actions $\sigma$ of $\Delta$. A single Borel reduction for both tests can be chosen with only two possible fundamental groups, both countable, one of index two in the other. The factor test is also complete analytic on the space of separable $\II_1$ factors.
\end{mainthm}

\subsection*{The mechanism}
Write $G=\log H$. We first represent the coset $t+G$ by a complete Hilbertian space. On an infinite measure space a countable group moves $t$ by elements of $D\subseteq G$. The centralizer on the base allows every translation in $\overline G$. To retain exactly $G$, we put a finite factor above each point, in such a way that an isomorphism of stabilized fibers remembers the coset and has scale one.

There is a compatibility issue even for a single desired translation. Choosing fiber isomorphisms separately gives no reason for the resulting map to intertwine the countable action. We put a copy of the metric label at \emph{every point of the orbit}, viewed from the current point. The countable action then just reindexes the list. For a desired translation, one measurable choice of maps on individual labels, used at their actual orbit points, automatically respects reindexing. Independent permutation groups for different entries let us make the choices without any summability condition along an orbit.

Our fiber construction uses the Gaussian transposition argument and coinduction method of \cite[Sections 8--10]{Hex}. We prove the needed assertions for lists, using a product of free groups in the first vertex. This change makes it possible to exclude property~(T) subfactors in finite corners, while retaining the stable rigidity theorem of Popa and Vaes \cite{PV3}. We then apply two results of Deprez to identify the base of every stable isomorphism. Finally we reindex two families of groups simultaneously on a finite section of the base. This last step gives a single acting group for all parameters and all compressions.

\section{Hilbertian models of cosets}\label{sec:cosets}

We first derive Theorem~\ref{th:main} and Corollary~\ref{cor:fixed} from Theorem~\ref{th:transfer}. The point is to build the required spaces for a possibly very fine Polish group topology without making any choice on the quotient of the line.

\begin{lemma}\label{lem:cosets}
For every Polishable Borel subgroup $G$ of $(\R,+)$ there are Borel codes $U_t$, $t\in\R$, for Hilbertian spaces such that
\[
                       U_t\iso U_u\quad\Longleftrightarrow\quad u-t\in G.
\]
\end{lemma}
\begin{proof}
Give $G$ its Polish group topology. Its inclusion in $\R$ is a Borel homomorphism and hence continuous. Use a compatible complete invariant metric on $G$, writing $|g|_G$ for distance to zero. Such a metric exists since $G$ is abelian. Indeed a compatible invariant metric has a completion which is a topological group, in which $G$ is a dense $G_\delta$ subgroup and so equals the completion.

Let $E$ be a countable dense subgroup in this topology, $E^*=E\setminus\{0\}$. Define
\[
 P=\left\{n\in\Z^{E^*}:\|n\|=\sum_{g\in E^*}|g|_G\,|n_g|<\infty\right\},
 \qquad
 \rho(n)=\sum_{g\in E^*} n_g g .
\]
The group $P$ is closed in the corresponding weighted $\ell^1$ space. Finite sequences are dense in it. The sum defining $\rho$ converges unconditionally in $G$ and gives a continuous homomorphism. To see surjectivity, for $x\in G$ take $c_0=0$ and $c_j\in E$ within $2^{-j}$ of $x$ for $j\ge1$. The increments $c_j-c_{j-1}$ have summable lengths. Counting the occurrences of each nonzero increment gives $n\in P$ with $\rho(n)=x$.

Choose real unit vectors $v_n$ with
\[
                   \langle v_n,v_m\rangle=\exp(-\|n-m\|).
\]
Indeed $r^{|i-j|}$ on $\Z$ is positive definite for $0<r<1$ by the Poisson kernel, and we can take pointwise limits of finite products with $r=\exp(-|g|_G)$. Let $f:\R\to(0,1)$ be continuous and injective. In an orthogonal sum take
\[
                 U_t=\{0\}\cup
                 \{(2,v_n,f(t+\rho(n))):n\in P\}.
\]
A Cauchy sequence of vectors $v_n$ has Cauchy indices for the metric of $P$. Thus $U_t$ is complete. The zero vector and the finitely supported indices give Borel dense sequences. The nonzero part has diameter at most $\sqrt3$, and every point in it has norm greater than $2$. When $P$ is nontrivial this distinguishes the origin, and the distances to it determine the set $t+G$. When $P$ is trivial the single distance determines $t$. Conversely if $\rho(k)=t-u$, replacing $n$ by $n+k$ gives an isometry onto $U_u$.
\end{proof}

We use two elementary operations on codes. For any Hilbertian distance $d$, the kernel $\exp(-d^2)$ gives a unit sphere realization with distance
\[
                          d^\circ=\sqrt{2-2\exp(-d^2)}.
\]
Positivity follows by expanding $\exp(2\langle x,y\rangle)$ into tensor powers and multiplying by the two factors coming from the norms. The change of distance is invertible and preserves completeness. Countably many such realizations can be put in orthogonal subspaces. Distances between different pieces are $\sqrt2$, and the classes of the relation $d^\circ<\sqrt2$ recover the pieces. In particular we may double every label in Theorem~\ref{th:transfer} this way to ensure that it has at least two points.

We also use a code $[U,W]$ for an \emph{ordered} pair. Realize $U,W$ by the preceding kernel on unit spheres in separate summands. Multiply the second realization by two. Give the two pieces additional constant coordinates of lengths $4$ and $8$ in separate orthogonal directions, and include the origin. Only the origin has both distances $\sqrt{17}$ and $\sqrt{68}$ to other points, and these distances recover the two pieces in order. All these operations are Borel on dense distance matrices.

\begin{proof}[Proof of Theorem~\ref{th:main} and Corollary~\ref{cor:fixed} assuming Theorem~\ref{th:transfer}]
Take $G=\log H$, $T$ its closure in the line, and $D\le G$ countable dense in $T$. This permits $T=\{0\}$, discrete $T$, and $T=\R$. Use $V_{W,t}=[U_t,W]$. Lemma~\ref{lem:cosets} gives \eqref{eq:dense}--\eqref{eq:sim}, and \eqref{eq:scales} gives all the assertions concerning the factors and the relations.

For the last assertion of the corollary, isomorphism of separable $\II_1$ factors reduces to an orbit relation of the unitary group on a separable Hilbert space \cite[Section 5]{ST}. Concretely, pass Borelly to the representation with infinite multiplicity. Isomorphisms are then spatial since the commutants are properly infinite. By realification the unitary group is a closed subgroup of the real orthogonal group. Inducing the action to the latter group preserves the original orbit relation on the natural Borel copy of the original space \cite[Section 3.5]{GaoBook}. Now use Gao's reduction of orthogonal group orbits to Hilbertian isometry \cite[Theorem 4.3]{Gao}. This gives the asserted reductions.
\end{proof}

\begin{remark}
Using also \cite[Corollary B]{Hex}, one can start with the orbit relation of any Borel action of a Polish group. This further consequence uses the universality result of that preprint. The explicit coset construction and the proofs of our theorems below are independent of that result.
\end{remark}

\section{Gaussian actions and lists of metric spaces}\label{sec:gauss}

Let $S$ be the group of finitely supported permutations of $\N$. We recall the argument of \cite[Section 8]{Hex} in a form that keeps track of the maps under permutations of a list. A conjugacy of actions \emph{through} an isomorphism $\delta$ of their acting groups is a probability isomorphism $U$ satisfying $U(gx)=\delta(g)U(x)$.

\subsection{One entry}

Let $V$ have at least two points, and let $(x_n)$ be a dense sequence with every term repeated infinitely often. On
\[
 E_V=\{q\in V^\N:\textstyle\sum_n d(q_n,x_n)^2<\infty\}
\]
use the $\ell^2$ distance $d_2$. Subtracting the reference sequence in an ambient Hilbert space shows that this distance is Hilbertian. Let $\Hil_V$ be the real Hilbert space generated by unit vectors $\xi_q$, $q\in E_V$, with Gram matrix
\[
                     \langle \xi_q,\xi_{q'}\rangle=\exp(-d_2(q,q')^2).
\]
The sequences obtained from $(x_n)$ by finitely many substitutions from the same dense sequence are dense in $E_V$. Thus $\Hil_V$ is separable. The action of $S$ permuting the coordinates of $q$ defines an orthogonal representation $\pi_V(s)\xi_q=\xi_{sq}$.

Write $\alpha_V$ for its Gaussian pmp action on a probability space $B_V$. We use the usual convention identifying $\Hil_V$ with the first chaos, the real linear space of centered Gaussian variables with covariance given by its inner product. In orthonormal coordinates these are linear combinations of independent standard normals. Orthogonal maps of the spaces induce probability isomorphisms, compatible with composition modulo null sets. The action on the $j$th homogeneous chaos is the symmetric $j$th tensor power. This follows by expanding the functions $\exp(X_h-\|h\|^2/2)$, where $X_h$ is the variable corresponding to $h$. Their inner products are $\exp(\langle h,k\rangle)$ and their span is dense by the finite-dimensional Hermite expansion and approximation by cylinder functions. Independent copies correspond to orthogonal direct sums.

\begin{lemma}\label{lem:one}
If $V\iso W$, the actions $\alpha_V,\alpha_W$ are conjugate through an automorphism of $S$. Every nonempty finite or countable diagonal power of $\alpha_V$ is ergodic. Conjugacy of such powers for $V,W$ through an automorphism of $S$ implies $V\iso W$.
\end{lemma}
\begin{proof}
For an onto isometry $\varphi:V\to W$ and the second reference sequence $(y_n)$, choose $\theta\in\Sym(\N)$ with
\[
                   \sum_n d_W(\varphi(x_n),y_{\theta n})^2<\infty.
\]
Alternate between the least unused source and the least unused target, choosing a fresh partner within $2^{-j}$ at step $j$. The map $q\mapsto q'$ with $q'_{\theta n}=\varphi(q_n)$ is an isometry from $E_V$ onto $E_W$ by the triangle inequality in $\ell^2$. It intertwines the permutations through $\Ad\theta$, and the resulting orthogonal map induces the required conjugacy.

For the converse we read the distances from transpositions $\tau_{mn}$ with $\min(m,n)\to\infty$. Set
\[
                  c_{mn}=\exp(-2d(x_m,x_n)^2).
\]
In any of the diagonal powers, let $H_k$ be the closed span in the first chaos of the copies of $\xi_q$ for which $q_i=x_i$ whenever $i>k$. These subspaces increase to a dense union. For $m,n>k$ distinct, the two changed terms of the distance give
\[
           \langle v,\pi(\tau_{mn})w\rangle=c_{mn}\langle v,w\rangle
           \qquad(v,w\in H_k),
\]
where $\pi$ is the direct sum representation on the first chaos. On tensor products of $j$ such vectors the coefficient multiplier is $c_{mn}^j$. Approximation by finite sums of tensors, uniformly in the norm-one operators concerned, gives
\[
       \langle f,\kappa(\tau_{mn})f\rangle
                = c_{mn}^j\|f\|_2^2+o(1)
\]
for each fixed vector in the $j$th chaos, with $\kappa$ the Koopman representation. Truncate the chaos decomposition of a mean-zero unit vector. Since $c_{mn}^j\le c_{mn}$ for $j\ge1$ and the tail contributes at most its squared norm, we obtain
\begin{equation}\label{eq:swap}
             \langle f,\kappa(\tau_{mn})f\rangle\le c_{mn}+o(1),
\end{equation}
with asymptotic equality for first-chaos unit vectors. Two distinct reference values recur arbitrarily far out, proving ergodicity.

Every automorphism of $S$ comes from a permutation $\theta$ of $\N$. Indeed among the elements of order two, transpositions are characterized by the product with every conjugate having order at most three. Given at least two disjoint transpositions, choose a conjugate making an alternating path of four edges on five vertices with the first two, keeping all the others fixed. The product has order five. The infinite maximal sets of pairwise noncommuting transpositions are exactly the stars at single vertices, and their pairwise intersections recover the transpositions.

A conjugacy of diagonal powers thus matches $\tau_{mn}$ with $\tau_{\theta m,\theta n}$. Apply \eqref{eq:swap} to the image of a first-chaos unit vector, and then to the inverse conjugacy. With primes referring to $W$, this gives
\[
                   c_{mn}-c'_{\theta m,\theta n}\longrightarrow0
                   \qquad(\min(m,n)\to\infty).
\]
If $x_{n_j}\to x$ along distinct indices, $y_{\theta n_j}$ is Cauchy, since coefficients approaching one correspond to distances approaching zero. Interlacing two choices shows that the limit depends only on $x$. The same coefficient formula recovers all distances between limits. The inverse permutation gives the inverse isometry by taking the matched sequences themselves.
\end{proof}

\subsection{An independently acting group for each entry}

Let $I$ be countably infinite, put $S_I=\bigoplus_{i\in I} S_i$ with $S_i=S$, and write $\mathbf V=(V_i)_{i\in I}$. On $B_{\mathbf V}=\prod_i B_{V_i}$ let $S_i$ act by $\alpha_{V_i}$ on its own coordinate only. Call the resulting action $\alpha_{\mathbf V}$.

\begin{lemma}\label{lem:list}
If the countably infinite diagonal powers of $\alpha_{\mathbf V}$ and $\alpha_{\mathbf W}$ are conjugate through an automorphism of $S_I$, there is a permutation $\sigma$ of $I$ with $V_i\iso W_{\sigma i}$ for every $i$. Conversely, given such a matching, the two original actions are conjugate by a permutation of coordinates followed by entrywise maps.
\end{lemma}
\begin{proof}
The minimal nontrivial normal subgroups of $S_I$ are the finitary alternating groups $A_i\le S_i$. Simplicity follows from simplicity of the finite alternating groups of degree at least five by exhaustion. If an element is nontrivial in coordinate $i$, its commutator with a suitable transposition in $S_i$ is nontrivial and belongs to $A_i$. Also $S_i$ is the centralizer of the $A_j$ for $j\ne i$ since the centralizer of the finitary alternating group in $S$ is trivial. Thus automorphisms permute the $S_i$.

In the diagonal power, functions invariant under all $S_j$ for $j\ne i$ are precisely the functions of the copies of coordinate $i$. This follows by Lemma~\ref{lem:one} and conditional expectation onto increasing finite products of the coordinate spaces. Restricting the conjugacy to these invariant algebras gives the matched diagonal conjugacies, hence the isometries by that lemma. Its forward construction applied separately to each entry proves the converse.
\end{proof}

The separate groups matter here. Each entry uses its own square-summable matching. No bound on the sum of the matching errors over $I$ is needed.

\section{A probability action that detects the list and the scale}\label{sec:fiber}

Let $F=\mathbb F(a,b)$ be free of rank two. For each countably infinite $I$ use the groups
\[
 K_1=F\times F,\quad u=(a,a),\quad C=\langle u\rangle,\quad
 L=S_I\times\langle\zeta\rangle,\quad K_2=C\times L,\quad
 K=K(I)=K_1*_{C}K_2,
\]
where $\zeta$ has infinite order. A permutation of $I$ acts by an automorphism of $K$ fixing $K_1$ and $\zeta$ and permuting the copies of $S$. We will need both this functoriality and a restriction on the finite subalgebras that can occur in the crossed products.

\begin{prop}\label{prop:fiber}
A list $\mathbf V$ as in Section~\ref{sec:gauss} gives a free ergodic pmp action $K\Act Z_{\mathbf V}$. For its crossed product $P_{\mathbf V}$ and $c>0$,
\[
 P_{\mathbf V}\cong P_{\mathbf W}^{c}
 \quad\Longleftrightarrow\quad
 c=1\ \text{and}\ V_i\iso W_{\sigma i}\text{ for all }i
       \text{ for some }\sigma\in\Sym(I).
\]
Every such isomorphism preserves the canonical Cartans up to a unitary. Permuting the list lifts to conjugacy through the corresponding automorphism of $K$. These lifts respect composition and transport entrywise conjugacies by the same reindexing. The actions and the permutation lifts can be taken Borel in the codes.
\end{prop}

\subsection{Coinduction and stability}
Extend $\alpha_{\mathbf V}$ to $L$ with $\zeta$ acting trivially, writing $\alpha$ for the extension. Coinduce from $L$ to $K$. In the function model,
\[
 Z_{\mathbf V}=\{f:K\to B_{\mathbf V}:f(kl)=\alpha(l)^{-1}f(k)
                         \text{ for }k\in K,\ l\in L\},\qquad
 (gf)(k)=f(g^{-1}k).
\]
A transversal of $K/L$ identifies this with a product of independent copies of $B_{\mathbf V}$. The probability measure is independent of the transversal since $\alpha$ preserves measure. The countable group actions here can always be realized on conull standard Borel sets.

Suppose $\delta\in\Aut(K)$ preserves $L$ and $U$ conjugates the base actions through $\delta|_L$. The map
\begin{equation}\label{eq:lift}
                         f\longmapsto U\circ f\circ\delta^{-1}
\end{equation}
is well defined by the equivariance equation. It is probability preserving, as seen by using a transversal and its $\delta$-image, and is a conjugacy through $\delta$. Both permutations of $I$ and entrywise automorphisms of the $S_i$ extend as required, fixing $K_1$ and $\zeta$. Formula \eqref{eq:lift} respects composition, proving the compatibility assertion and the implication from matched lists to isomorphic factors.

For the converse we give the details of the change of vertex group in the construction of \cite[Section 9]{Hex}. The tree of the amalgam gives
\begin{equation}\label{eq:tree}
 K_2\cap gK_2g^{-1}\subset C\quad(g\notin K_2),
 \qquad K_1\cap gK_2g^{-1}\subset gCg^{-1}\quad(g\in K).
\end{equation}
Indeed a common stabilizer fixes the path between the vertices. Use the first edge at $K_2$ in the first case and the last edge at $gK_2$ in the second, with $C$ normal in $K_2$. In particular $K_1$ acts freely on $K/L$, and $L\cap gLg^{-1}=\{1\}$ for $g\notin K_2$. Thus every nonidentity element moves some coset of $L$. A fixed point of that element would impose equality of two independent nonatomic coordinates after a fixed base automorphism, a null event. Choosing representatives equivariantly on each $K_1$-orbit identifies the restriction to $K_1$ as a generalized Bernoulli action with free index action. This proves ergodicity.

The two commuting subgroups $F\times\{1\}$ and $\{1\}\times F$ are nonamenable, the former normal in $K_1$, and the latter has trivial stabilizers on $K/L$. Both the former and $C$ have infinite orbits there. The edge $C$ is infinite amenable, proper and normal in $K_2$, with trivial intersection with its conjugate by $(b,1)$. These are the hypotheses of \cite[Theorem 6.7(2)]{PV3}. In particular, the nonfaithfulness of the auxiliary $L$-action causes no difficulty, since freeness is required of the coinduced action.

There is no nontrivial finite normal subgroup of $K$. Indeed, for $x$ in such a subgroup, the centralizer of $x$ has finite index, so contains $\zeta^m$ for some $m>0$ and some $g\in K_1\setminus C$. The centralizer of any nonidentity element of $L$ is contained in $K_2$ by \eqref{eq:tree}. Since $x$ centralizes both $\zeta^m$ and $g\zeta^m g^{-1}$, it belongs to $K_2\cap gK_2g^{-1}\subset C$, and is trivial by torsion-freeness of $C$.

Apply the precise conclusion of \cite[Lemma 6.5 and Theorem 6.7]{PV3} to an isomorphism $P_{\mathbf V}\cong P_{\mathbf W}^c$. The scale is the order of a finite normal subgroup of the source divided by the index of a subgroup of the target. Therefore $c\le1$, and reversing the isomorphism gives $1/c\le1$. At $c=1$ the same result gives a conjugacy through some $\delta\in\Aut(K)$. It also gives unitary conjugacy of the specified Cartans for the given isomorphism, since the remaining character twist fixes the Cartan pointwise.

\subsection{Recovery of the probability action of the direct sum}
The coordinates in $K_2/L$ can be indexed by $C$. On them $\zeta$ acts trivially and $S_I$ acts diagonally by $\alpha_{\mathbf V}$. For $m\ne0$ the fixed algebra of $\zeta^m$ is exactly the algebra of these coordinates. In fact, every orbit of $\zeta^m$ on the complement is infinite by \eqref{eq:tree}, and choosing representatives by successive powers along each such orbit identifies the remaining action with a Bernoulli shift. The same reasoning shows that $u^p\zeta^q$ is ergodic whenever $p\ne0$. No nonzero power then fixes any coset, by \eqref{eq:tree} off $K_2/L$ and by translation on $C$ on that subset.

Now $\delta(\zeta)$ is nonergodic. If all its orbits on $K/L$ were infinite the shift description would give ergodicity. Thus some nonzero power belongs to $gLg^{-1}$ for some $g\in K$. Its centralizer contains $\delta(K_2)$ and lies in $gK_2g^{-1}$. The inverse conjugacy gives $\delta^{-1}(K_2)\subset hK_2h^{-1}$ for some $h$. Hence
\[
 K_2\subset\delta(h)\delta(K_2)\delta(h)^{-1}
      \subset\delta(h)gK_2g^{-1}\delta(h)^{-1}.
\]
By \eqref{eq:tree} the outer terms are equal. After inner conjugation we have $\delta(K_2)=K_2$.

The torsion elements of $K_2$ form $S_I$, and the center is $\langle u,\zeta\rangle$. Nonergodicity forces $\delta(\zeta)=\zeta^m$ for some $m\ne0$. Restricting the conjugacy to the fixed algebras of $\zeta$ and $\zeta^m$ gives precisely a conjugacy of the diagonal powers of the two $S_I$-actions through $\delta|_{S_I}$. Lemma~\ref{lem:list} recovers the list.

\subsection{Measurable models and choices}\label{sec:models}
We detail the measurability needed for Proposition~\ref{prop:fiber} and for its use over a base. Repeat the given dense sequences via a fixed surjection with infinite fibers. Index all finite substitutions by maps $\psi:\N\to\N$ equal to the identity off a finite set, using $q_i=x_{\psi(i)}$. This countable set of indices is preserved by the coordinate permutations. Its Gram matrix is Borel since every entry uses only finitely many distances. Gram--Schmidt, skipping zero residuals, gives Borel matrices for the orthogonal operators on a fixed real $\ell^2$. Indeed the space is infinite dimensional, since in finite dimension the increasing subspaces $H_k$ for one copy would stabilize, making some transpositions scalars of modulus less than one.

The Gaussian construction on independent standard normals is Borel in the orthogonal operators. For instance its Koopman representation is strongly continuous by the decomposition into symmetric tensor powers. Probability automorphisms admit jointly Borel representatives in the automorphism and the point, modulo a null set for each automorphism. On the unit interval one can take the pullback of the identity coordinate by the inverse Koopman map using limits of the dyadic conditional expectations. The same observation applies on any fixed standard nonatomic probability space. Products, coinduction and \eqref{eq:lift} now give Borel families by the coordinate formulas, using one fixed transversal for each group. This completes the proof of Proposition~\ref{prop:fiber}.

For two measurable fields of isometric entries over a standard $\sigma$-finite base, one may choose conjugacies of the Gaussian actions measurably for the completed base measure. In the product of the probability automorphism group with $\Sym(\N)$ the equations for a conjugacy through $\Ad\theta$ are countably many Borel tests, and the sections are nonempty by Lemma~\ref{lem:one}. Apply Jankov--von Neumann \cite[Theorem 18.1]{Kechris} and take a Borel version almost everywhere. We only make this choice for a fixed pair of parameters and a fixed scale.

\subsection{Excluding rigid subfactors}\label{sec:exclude}

We need a property of $K$ which holds for arbitrary tracial actions on an abelian algebra. Write $P\prec_M Q$ for Popa's intertwining relation. We use its two standard criteria \cite[Section 2.3]{PV3}. For a unital subalgebra $P\subset pMp$ of a corner of a finite tracial algebra and a unital $Q\subset M$, failure of intertwining gives unitaries $v_j\in P$ with $\|E_Q(xv_jy)\|_2\to0$ for all $x,y\in M$. Intertwining gives a nonzero normal homomorphism from $P$ to a corner of a finite matrix algebra over $Q$.

\begin{lemma}\label{lem:exclude}
Let $D_0$ be an abelian tracial von Neumann algebra with separable predual on which $K$ acts preserving the trace. No corner of any finite matrix amplification of $D_0\rtimes K$ contains a copy of $L(G_0)$ for an infinite ICC property~\textup{(T)} group $G_0$.
\end{lemma}
\begin{proof}
Put $D_1=M_n(D_0)$ and let the action fix the matrix factor. The tracial algebra $M=D_1\rtimes K$ is the amalgamated free product of the two $D_1\rtimes K_i$ over $D_1\rtimes C$. Suppose $P\subset pMp$ is a copy of $L(G_0)$, of unit $p$.

We recall the uniformity argument used twice below. If normal unital trace-preserving completely positive maps $m_j$ tend pointwise in $2$-norm to the identity on the ambient algebra, then convergence is uniform on the unit ball of $P$. Indeed, in the correspondence of $m_j$ the distinguished unit vector $\xi_j$ satisfies
\[
 \|x-m_j(x)\|_2^2\le\|x\xi_j-\xi_jx\|^2
            =2\|x\|_2^2-2\operatorname{Re}\tau(x^*m_j(x)).
\]
This follows by giving $x\otimes y$ squared norm $\tau(y^*m_j(x^*x)y)$ and taking $\xi_j=1\otimes1$. On the bimodule compressed by $p$ on both sides, $p\xi_j p$ is almost invariant under conjugation by the group unitaries. Property~(T) makes its distance to the invariant subspace tend to zero. The invariant vectors commute with $P$ by normality. The two off-diagonal parts of $\xi_j$ relative to $p$ tend to zero since $\|p\xi_j-\xi_j p\|\to0$, proving the assertion.

Apply this to the word-length multipliers of the amalgam, $d u_g\mapsto r^{|g|}d u_g$, $r\uparrow1$, with $|g|$ the reduced syllable length outside $C$. For some $r<1$ the trace pairing of each unitary of $P$ with its image is bounded below by $\tau(p)/2$. By \cite[Theorem 5.4]{PV3}, either $P\prec_M D_1\rtimes C$ or the algebra generated by its normalizer in $pMp$ intertwines into $D_1\rtimes K_i$ for some $i$. In either case $P\prec_M D_1\rtimes K_i$. Factoriality embeds $P$ into a corner of a finite matrix amplification of this vertex algebra.

Both vertex groups have normalized positive definite $c_0$ functions converging pointwise to one. For $K_1$ use $\exp(-\epsilon(|g|+|h|))$ for the two free word lengths, since tree distance is squared Hilbert distance via edge indicators. For $K_2$ use F\o lner coefficients, since $S_I$ is locally finite and $K_2$ is amenable. The associated Fourier multipliers on the matrix-amplified vertex converge uniformly on the embedded unit ball by the preceding argument. If this copy of $P$ failed to intertwine into the matrix-amplified coefficient algebra, the unitary criterion would give a sequence whose every fixed Fourier coefficient tends to zero in $2$-norm. By Parseval, each fixed $c_0$ multiplier then sends this sequence to zero in $2$-norm, a contradiction. But intertwining into a finite matrix algebra over $D_0$ is impossible, since its matrix amplifications have bounded finite type~I degree and $P$ is a diffuse factor.
\end{proof}

\section{An infinite measure action and its probability fibers}\label{sec:base}

Fix the data of Theorem~\ref{th:transfer}. We use a free action on an infinite measure space $Y$ with a coordinate $t\in T$. Two features will be useful. The acting group is locally finite, so its orbit relation on a finite section is hyperfinite. It also has a direct factor acting by translations of a countable coordinate, which will absorb a diagonal amplification.

\subsection{The base action}
Set
\[
 P_2=\bigoplus_{\N}\Z/2,\qquad J=\N\times P_2,\qquad
 \Lambda=\big((\Z/2)^{(J)}\rtimes P_2\big)\times P_2.
\]
Here $(\Z/2)^{(J)}$ is the finitely supported sum and the middle $P_2$ shifts the column index in every row. Every finitely generated subgroup of $\Lambda$ is a finite $2$-group, since finitely many shifts move a finite set of indices through a finite set.

Choose $b_j\ge0$ generating $D$ as a group, allowing repetitions and zeros. In row $j$ take independent bits with probabilities
\[
        p_j(0)=\frac{e^{b_j}}{1+e^{b_j}},\qquad
        p_j(1)=\frac{1}{1+e^{b_j}}.
\]
With $\nu$ the product law on the whole array, put
\[
         Y=\{0,1\}^J\times T\times P_2,\qquad
         d\eta(x,t,r)=d\nu(x)\, e^t\,dm_T(t)\,d\#(r),
\]
where $m_T$ is Lebesgue measure for $T=\R$ and counting measure otherwise. The two copies of $P_2$ act respectively by shifts of columns and translations of $r$. The generator at $(j,k)$ flips the corresponding bit and adds $(1-2x_{jk})b_j$ to $t$. These involutions commute and transform under the shifts as required. The probability ratio makes each flip measure preserving. This construction uses the biased bits in the proof of \cite[Theorem 5.3]{PV1}.

For a nonsingular automorphism $\delta$ we say its scale is $a$ if $\eta(\delta E)=a\eta(E)$ for every measurable $E$. Write $t(y)$ for the $T$ coordinate.

\begin{lemma}\label{lem:centralizer}
The action $\Lambda\Act Y$ is free, ergodic and infinite measure preserving. Every nonsingular automorphism centralizing it has, for some $s\in T$, scale $e^s$ and $t(\delta y)=t(y)+s$ almost everywhere. Conversely $\delta_s(x,t,r)=(x,t+s,r)$ centralizes the action for every $s\in T$.
\end{lemma}
\begin{proof}
A nonzero column shift, even with finitely many flips, can fix a point only if infinitely many independent pairs in one row agree. This is null. The remaining nonidentity elements have no fixed points. Column shifts are ergodic on the bit array by independence of disjoint finite sets of columns. Thus a bounded invariant function on $Y$ depends only on $t$ by also using translations of $r$. Each flip forces invariance under $b_j$, since the relevant bit values have positive probability. Invariance under the dense subgroup $D$ implies constancy by continuity of translations in local $L^1$ for Haar measure. The last coordinate makes the measure infinite even when $T=\{0\}$.

Commutation with column shifts induces a map on their invariant coordinates $(t,r)$. Commutation with the last $P_2$ puts it in the form
\[
                    (t,r)\longmapsto (f(t),r+c(t)).
\]
Applying the same argument to the inverse shows that this is a measure-class automorphism. Disintegrating over these coordinates gives nonsingular maps between bit arrays almost everywhere. Each commutes with column shifts, so its pushforward of $\nu$ is an invariant probability equivalent to $\nu$, and equals $\nu$ by ergodicity.

For $b_j>0$, fix $(t,r)$ outside the exceptional sets and consider the event $x_{jk}=0$. Commuting with the flip shows that $f(t+b_j)-f(t)$ is either $b_j$ or $-b_j$ according to the output bit. The negative choice would map the entire zero event into the strictly smaller one event, contradicting preservation of $\nu$. Hence $f(t+b_j)=f(t)+b_j$, and the last coordinate gives $c(t+b_j)=c(t)$. Thus $f(t)-t$ and $c(t)$ are essentially constant, by the same density argument applied to their level sets in a countable separating family. This includes the one-point $T$. The formula for the scale follows by change of variables. The converse follows from the action formulas.
\end{proof}

\subsection{Putting the list on the orbit}
Use $I=\Lambda$ in Proposition~\ref{prop:fiber}. Over $y\in Y$ take the list
\begin{equation}\label{eq:orbitlist}
                \mathbf V_z(y)_h=V_{z,t(h^{-1}y)},\qquad h\in\Lambda .
\end{equation}
All entries are isometric to $V_{z,t(y)}$ by \eqref{eq:dense}, since the increments of $t$ belong to $D$. At $\lambda y$ the list is reindexed by $h\mapsto\lambda h$. Write $J^z_\lambda(y)$ for the lift of this permutation from the fiber over $y$ to the fiber over $\lambda y$. By \eqref{eq:lift} these lifts define a measure preserving action on the total space
\[
                Z_z^*=\{(y,\omega):y\in Y,\ \omega\in Z_{\mathbf V_z(y)}\}
\]
with probability measures integrated against $\eta$. They conjugate the fiberwise $K$-action through the automorphisms of $K$ induced by left translation on $\Lambda$.

Let
\[
 B_z^0=\Linf(Z_z^*)\rtimes K,\qquad B_z=B_z^0\vot\B(\ell^2).
\]
The center is $\Linf(Y)$ and the fibers of $B_z$ are $P_{\mathbf V_z(y)}\vot\B(\ell^2)$. Indeed the regular representation disintegrates over $Y$ into the regular representations of the fiber actions, which are free and ergodic. Use the integrals of the stabilized probability traces. The lifts induce trace-preserving automorphisms $\beta^z_\lambda$ of $B_z$, sending the group unitaries to the correspondingly reindexed ones and fixing the last matrix factor.

\begin{lemma}\label{lem:lift}
If $s\in T$ and $V_{z,0}\iso V_{w,s}$, there is a measure isomorphism of scale $e^s$ from $Z_z^*$ to $Z_w^*$ over $\delta_s$. It carries fiberwise $K$-orbits onto $K$-orbits and intertwines the $\Lambda$-actions.
\end{lemma}
\begin{proof}
For $v\in Y$, the spaces $V_{z,t(v)}$ and $V_{w,t(v)+s}$ are isometric by \eqref{eq:sim}. Choose a measurable pair consisting of a conjugacy of their Gaussian actions and a permutation implementing the group automorphism as in Section~\ref{sec:models}. In entry $h$ over $y$ use exactly the pair chosen at $h^{-1}y$. The direct sum of group automorphisms and product of probability maps give, by \eqref{eq:lift}, a probability isomorphism $U_s(y)$ of the coinduced spaces over $y$ and $\delta_s y$. We have
\[
 U_s(\lambda y)J^z_\lambda(y)=J^w_\lambda(\delta_s y)U_s(y).
\]
Indeed in the target position $\lambda h$ the choice on the left was made at $(\lambda h)^{-1}\lambda y=h^{-1}y$, and $h^{-1}\delta_s y=\delta_s h^{-1}y$. The same identities hold for the maps of the groups in \eqref{eq:lift}. Countability permits discarding all exceptional sets for these equalities at once. The resulting map has the required properties by Lemma~\ref{lem:centralizer}. This uses one measurable choice for fixed $z,w,s$ only.
\end{proof}

\section{Determining all isomorphism scales}\label{sec:outer}

We now add the action that forces any stable factor isomorphism to respect the base, up to an inner automorphism. This will leave two distinct rigidity questions. The action on the center determines the translation of $t$, and the probability fibers test that translation against the metric labels.

\subsection{The auxiliary action of Deprez}

Use \cite[Construction 7.2 and Proposition 7.3]{Deprez} with $k=1$ and the group $\Lambda$ of Section~\ref{sec:base}. With $R=\mathbf F_2[X]$ this gives
\begin{equation}\label{eq:deprez}
 G_0=\SL_3(R)\ltimes R^3,\qquad
 \Gamma=G_0*_\Sigma(\Sigma\times\Lambda),\qquad
 \pi:\Gamma\longrightarrow\Lambda,\qquad N=\ker\pi ,
\end{equation}
where $\pi$ kills $G_0$ and is projection on the other vertex. For specificity, fix distinct positive integers $n_\lambda$ for $\lambda\in\Lambda\sqcup\{*\}$. Let $H_\lambda$ be the centralizer in $G_0$ of $(h_\lambda,0)$, where
\[
               h_\lambda=
               \begin{pmatrix}
               0&X^{2n_\lambda+1}&1\\
               1&0&0\\
               0&1&0
               \end{pmatrix}.
\]
Take $\Sigma=H_*$. The action $\alpha:\Gamma\Act X_0$ is the generalized Bernoulli action on the left cosets of
$\langle\lambda H_\lambda\lambda^{-1}:\lambda\in\Lambda\rangle$ with a two-point base of weights $1/3,2/3$.

We specify the properties from \cite[Theorem 7.1 and Proposition 7.3]{Deprez} that we will use. The group $G_0$ is infinite, perfect and has property~(T). Every homomorphism from $G_0$ to $\Lambda$ is trivial, as required there. In fact $G_0$ is finitely generated, and its image would be a perfect finite $2$-group. The edge group is amenable and has finitely many conjugates with finite intersection. Both vertex groups in \eqref{eq:deprez} contain it properly. The action is free ergodic pmp. Its restriction to $N$ is weakly mixing and cocycle superrigid for targets of finite type, that is, closed subgroups of the unitary group of a finite von Neumann algebra with separable predual. The normalizer of the $N$-action in $\Aut(X_0)$ is $\Gamma$ itself. For this last statement concerning the kernel, see Steps 2 and 3 in the proof of \cite[Theorem 7.1]{Deprez} and the generalized Bernoulli normalizer criterion at the start of that section. Also $N$ is generated by conjugates of $G_0$, so has no nontrivial homomorphism to $\Lambda$.

Thus \cite[Theorem 2.1]{Deprez} applies to $\Gamma\Act X_0\times Y$ given by $\alpha$ and $\pi$. Its conclusion in the form we need is that every nonsingular self orbit equivalence is, after composition with an element of the full group, of the form
\begin{equation}\label{eq:baseoe}
                    \id_{X_0}\times\delta,\qquad
                    \delta\in\Aut_{\rm ns}(Y),\quad
                    \delta\lambda=\lambda\delta\quad(\lambda\in\Lambda).
\end{equation}
An element of the full group moves almost every point within its orbit.

\subsection{The coefficient algebras}

Put $A=\Linf(X_0)$ and
\[
                  C_z=A\vot B_z,\qquad
                  Q_z=C_z\rtimes_{\alpha\otimes(\beta^z\circ\pi)}\Gamma .
\]
The action on the center $X_0\times Y$ is free by freeness on $X_0$. It is ergodic by ergodicity of $N$ on $X_0$ and of $\Lambda$ on $Y$. In particular $\cent(C_z)'\cap Q_z=C_z$ by Fourier expansion, and $Q_z$ is a semifinite factor with the canonical crossed product trace.

Before stabilization this is the algebra of a free measure preserving action on $X_0\times Z_z^*$ of the group
\begin{equation}\label{eq:omega}
             \Omega=K\rtimes\Gamma=(K\times N)\rtimes\Lambda .
\end{equation}
Here $\Gamma$ acts by $\alpha$ and the lifts of $\pi$, and conjugates $K$ by the left permutation of its index set. These identities on group unitaries identify the two crossed products with their canonical traces. Freeness follows first from the $X_0$ coordinate for elements with nontrivial $\Gamma$ component and then from fiberwise freeness for $K$. Write $\EE_z$ for the orbit relation. It is ergodic, and
\[
          Q_z=L(\EE_z)\vot\B(\ell^2),\qquad
          \mathcal D_z=A\vot\Linf(Z_z^*)\vot\ell^\infty(\N)
\]
is its stabilized Cartan inclusion. Lemma~\ref{lem:lift}, acting identically on $X_0$, already gives isomorphisms of the infinite relations at every scale on the right of \eqref{eq:scales}.

\begin{lemma}\label{lem:preserve}
If $\Phi:Q_z\to Q_w$ is an isomorphism, a unitary in $Q_w$ conjugates $\Phi(C_z)$ onto $C_w$.
\end{lemma}
\begin{proof}
We use the argument of Deprez's coefficient preservation theorem \cite[Theorem 3.1]{Deprez}. We give the two-algebra argument so that we can apply the criterion for regular subalgebras \cite[Proposition 3.2]{Deprez} inside a single factor.

\smallskip\noindent
\emph{Exclusion at the edge.}
Write $\Gamma_1=G_0$ and $\Gamma_2=\Sigma\times\Lambda$. For $H\le\Gamma$ put $Q_{w,H}=C_w\rtimes H$. The group $G_0$ is ICC. Conjugation by translations of an element with linear part $g\ne1$ varies the translation part by the infinite image of $1-g$ on $R^3$. A nonzero pure translation has infinite orbit under elementary matrices.

No finite trace corner of $Q_{w,\Sigma}$ contains a copy of $L(G_0)$. Indeed
\[
                     Q_{w,\Sigma}=(A\rtimes\Sigma)\vot B_w
\]
since $\Sigma\le N$. First take a finite measure set in $Y$ and a finite matrix cut in the stabilizing factor. This gives a matrix amplification of
\[
                  (A\vot(D_0\rtimes K))\rtimes\Sigma ,
\]
where $D_0$ is the abelian probability algebra of the restricted bundle and $\Sigma$ acts on $A$ only. As in Section~\ref{sec:exclude}, the F\o lner multipliers of $\Sigma$ would force a copy of $L(G_0)$ in any corner to intertwine into the coefficient algebra. This contradicts Lemma~\ref{lem:exclude} applied to $(A\vot D_0)\rtimes K$, where $K$ fixes $A$. This also handles matrix amplifications of the cuts. For general finite trace projections use comparison with these cuts on a nonzero central part. In detail, decompose $(A\rtimes\Sigma)\vot B_w^0$ into finite factors with normalized fiber traces, first restricting to a finite measure subset of $Y$ meeting the support. In its stabilization the trace of the proposed unit is positive and bounded by an integer on some nonzero central set. There it is subequivalent to the corresponding matrix cut. Restriction to that central set preserves injectivity by factoriality of $L(G_0)$.

\smallskip\noindent
\emph{Transfer to a finite algebra.}
Choose $p\in B_z$ of the form $1_E\otimes e_{11}$ for $0<\eta(E)<\infty$. Up to conjugating $\Phi$ by a unitary we can arrange $q=\Phi(p)\in B_w$ of the analogous form. Indeed $Q_w$ is a $\II_\infty$ factor, and we can take the base set for $q$ to have mass $\Tr_w(\Phi(p))$ since $Y$ is nonatomic of infinite mass. Put $P=pL(G_0)\subset pQ_zp$, using $G_0\le N$. The map from $L(G_0)$ to $P$ is faithful by the crossed product trace. The exclusion and the semifinite intertwining criterion \cite[Definition/Theorem 1.3]{Deprez} give
\[
                      \Phi(P)\not\prec_{Q_w} Q_{w,\Sigma}.
\]

Write $D=q(B_w\rtimes_{\beta^w}\Lambda)q$ and define the finite tracial algebras
\[
      \mathcal M=(A\rtimes\Gamma)\vot D,\qquad
      \mathcal M_H=(A\rtimes H)\vot D .
\]
The diagonal embedding $\theta:qQ_wq\to\mathcal M$ is the compression of
\[
          (a\otimes b)u_g\longmapsto a u_g\otimes b v_{\pi(g)},
\]
with $v$ the unitaries of $\Lambda$. It preserves normalized traces. For $F_0\subset qQ_wq$ we use
\begin{equation}\label{eq:inter}
       \theta(F_0)\prec_{\mathcal M}\mathcal M_H
                     \ \Longrightarrow\ F_0\prec_{Q_w} Q_{w,H}.
\end{equation}
Indeed let $(x_n)$ be a sequence of unitaries witnessing failure on the right. For $g,k\in\Gamma$, the squared $2$-norm of the expectation of
$(u_g\otimes1)\theta(x_n)(u_k\otimes1)$ onto $\mathcal M_H$ equals
\[
          \Tr_w(q)^{-1}
          \big\|E_{Q_{w,H}}(u_g x_n u_k)\big\|_{2,\Tr_w}^2 .
\]
Both sides sum the squared norms of the Fourier coefficients at $h$ with $ghk\in H$, with the indicated normalization. Multipliers from $A\vot D$ on either side are absorbed by bimodularity, and bounded approximation gives the criterion for all multipliers in $\mathcal M$.

\smallskip\noindent
\emph{Intertwining into a vertex.}
Write $\Psi=\theta\Phi$ on $pQ_zp$. By \eqref{eq:inter}, $\Psi(P)\not\prec_{\mathcal M}\mathcal M_\Sigma$. There is a sequence of group unitaries $v_j'=\Psi(pu_{g_j})$, $g_j\in G_0$, with
\[
                 \|E_{\mathcal M_\Sigma}(x v_j' y)\|_2\to0
                     \qquad(x,y\in\mathcal M).
\]
Recall why one may use a generating group in this criterion. Otherwise a finite sum of squared expectation norms is bounded below on that group. Enlarging the finite family, the sum can be taken over all pairs $x_i v x_k^*$. In the basic construction with Jones projection $e$ onto $L^2(\mathcal M_\Sigma)$ the sum is the trace pairing of $d=\sum_i x_i^*e x_i$ with $v^* d v$. The minimum norm element in the closed $L^2$ convex hull of the conjugates is therefore nonzero and commutes with $\Psi(P)$. A nonzero spectral cut away from zero has finite trace, giving the forbidden finite right dimension bimodule.

Use the word-length multipliers $m_r$ for
$\mathcal M=\mathcal M_{\Gamma_1}*_{\mathcal M_\Sigma}\mathcal M_{\Gamma_2}$.
They converge uniformly on the unit ball of $\Psi(P)$ by property~(T). The $v_j'$ normalize the abelian algebra $\Psi(pA)$. Thus \cite[Lemma 5.7]{PV3}, applied to the crossed product with coefficient $A\vot D$ and trivial action on $D$, gives $r_0<1$ and $\epsilon>0$ such that
\[
                 \tau(b^*m_{r_0}(b))\ge\epsilon
                       \qquad (b\in\mathcal U(\Psi(pA))).
\]
Here $\tau$ is the normalized trace. We explain the passage from this abelian algebra to $F_1=\Psi(p(A\rtimes G_0))$. In the free product deformation of \cite[Section 5.1]{PV3}, $E_{\mathcal M}\alpha_t=m_{r_t}$ with $r_t\to1$ as $t\to0$. The pairing is increasing in $r$ by orthogonality of the length spaces. For $t=2^{-n}$ with $n$ sufficiently large it follows that
\[
       \operatorname{Re}\tau((bv)^*\alpha_t(bv))\ge\epsilon/2
       \qquad (b\in\mathcal U(\Psi(pA)),\ v=\Psi(pu_g),\ g\in G_0).
\]
Indeed replacing $\alpha_t(v)$ by $v$ costs at most $\|\alpha_t(v)-v\|_2$, uniformly small by the multiplier estimate on $\Psi(P)$ and the trace pairing formula. The remaining trace is $\tau(b^*m_{r_t}(b))$.

The products $bv$ form a generating group of unitaries of $F_1$. This is sufficient in \cite[Theorem 5.4]{PV3}. In the first paragraph of its proof take the closed $L^2$ convex hull of $x^*\alpha_t(x)$ over that group. The trace bound makes the minimum norm element nonzero and invariance gives the intertwining equation for the group, hence for all of $F_1$. The rest of the theorem applies unchanged. Since $F_1$ contains $\Psi(P)$ it cannot intertwine into $\mathcal M_\Sigma$. Its normalizer algebra thus intertwines into some $\mathcal M_{\Gamma_i}$. It contains $\Psi(pC_zp)$, since $pA$ lies in $p(A\rtimes G_0)$ and $pB_zp$ commutes with the latter. By \eqref{eq:inter},
\[
                     \Phi(pC_zp)\prec_{Q_w} Q_{w,\Gamma_i}.
\]

\smallskip\noindent
\emph{Passage to the coefficient algebra.}
The corner $pC_zp$ is regular in $pQ_zp$. In fact each compressed group arrow acts between central pieces of this corner, since $\Gamma$ fixes the matrix units. Its action on $X_0\times E$ extends to a full group element by matching the complements of its domain and range along the ergodic action on the center. Such matching is obtained by successively matching unused points along an enumeration of the group. The remaining sets have equal mass, and ergodicity excludes two positive remainders. The extended map is implemented by a piecewise group unitary normalizing $pC_zp$. Cutting these unitaries recovers all compressed group arrows.

Now \cite[Proposition 1.5]{Deprez} gives $\Phi(pC_zp)\prec_{Q_w} C_w$, using $N\not\subset\Sigma$ and the finite intersection of conjugates of $\Sigma$ (a finite group extension has finite right dimension). To detail the recurrence used in that proposition, its proof excludes a nonzero central support remainder $r$ in $A\vot\cent(B_w)$ disjoint from its translates by all positive powers of a kernel element. Here for the first vertex one can use $\lambda g\lambda^{-1}g$, with $1\ne\lambda\in\Lambda$ and $g\in G_0\setminus\Sigma$, and for the other vertex its inverse. All positive powers of the chosen element begin with a syllable from the opposite vertex. Since these elements fix $Y$, almost every slice of $r$ over $Y$ has disjoint successive translates in the probability space $X_0$, and hence is null.

Repeating the argument for $\Phi^{-1}$ gives a finite corner of $C_w$ intertwining into $\Phi(C_z)$. Both algebras are regular in $Q_w$, their restricted traces are semifinite, and the relative commutant of each center is the corresponding algebra. Thus \cite[Proposition 3.2]{Deprez} inside the factor $Q_w$ gives a unitary $W$ conjugating
\[
  \ell^\infty(\N)\vot\B(\ell^2)\vot\Phi(C_z)
       \quad\text{onto}\quad
  \ell^\infty(\N)\vot\B(\ell^2)\vot C_w
\]
inside $\B(\ell^2)\vot\B(\ell^2)\vot Q_w$.

Here both stabilizations can be removed explicitly. For $i=z,w$, a row of isometries in the matrix factor of $B_i$ with orthogonal ranges summing to one absorbs the full matrix amplification of $C_i$. To absorb the diagonal amplification, fix a bijection $(j,r)\mapsto r_j$ from $\N\times P_2$ onto $P_2$. For fixed $j$, on the set with last coordinate $r$, act by the element $r_j-r$ of the last copy of $P_2$ in $\Lambda\le\Gamma$. This acts on $X_0$ as well. For each $j$ the piecewise map is an injection on the whole base and its range is a union of entire last-coordinate slices. The ranges partition the base. If $e_r$ denotes the central projection of the slice and $u_\gamma$ the group unitaries, then
\[
                v_j=\sum_{r\in P_2} u_{r_j-r} e_r
\]
is an isometry, the range projections are central in $C_i$ and sum to one, and $v_j C_i v_j^*=v_jv_j^* C_i$. The last equality follows by applying the inverse piecewise maps on the range. Thus the row $(v_j)_j$ sends $\ell^\infty(\N)\vot C_i$ onto $C_i$. Writing $R_i$ for the composite row that removes both amplifications, $R_w W(\id\otimes\Phi)(R_z)^*$ is a unitary in $Q_w$ with the claimed property.
\end{proof}

\subsection{The upper bound and the Cartan conclusion}

Let $\Phi:Q_z\to Q_w$ be an isomorphism and write $\Tr_w\circ\Phi=a\Tr_z$ with $a>0$. By Lemma~\ref{lem:preserve} we may suppose $\Phi(C_z)=C_w$. Its restriction to the centers gives a nonsingular map of $X_0\times Y$ onto itself, with the convention that characteristic functions go to characteristic functions of image sets.

This map preserves the orbit relation on the center in both directions. Indeed, a unitary $v$ normalizing $C_i$ induces a map $\psi$ on the center, and $vf=(f\circ\psi^{-1})v$ for all central $f$. The Fourier coefficient at $\gamma$ is supported where $f\circ\gamma^{-1}=f\circ\psi^{-1}$ for every $f$ in a countable separating family. These supports cover the base modulo null sets by unitarity. Thus $\psi$ is in the full group, and conversely the group unitaries already generate the orbit relation on the center. Apply this to $\Phi$ and its inverse. By \eqref{eq:baseoe}, composing with a full group element makes the center map $\id_{X_0}\times\delta$. This correction is implemented by a unitary normalizing $C_w$, obtained as a sum of group unitaries cut by the corresponding source projections.

By Lemma~\ref{lem:centralizer}, $\delta$ has scale $e^s$ and changes $t$ to $t+s$ for some $s\in T$. Disintegrate $\Phi|_{C_z}$ over this base map. To recall the direct integral argument, pull the target field back by the base map, changing to the equivalent base measure. The map of algebras is then center-linear. In direct integrals of standard forms its implementing unitary commutes with the diagonal multiplication algebra, hence decomposes. Applying it and its inverse to measurable countable generating sections gives fiber isomorphisms almost everywhere.

The image of the rank-one matrix cut in a source fiber is a nonzero finite projection of some trace $c$ in the target fiber. Taking corners gives
\[
                  P_{\mathbf V_z(y)}\cong P_{\mathbf V_w(\delta y)}^c .
\]
By Proposition~\ref{prop:fiber}, $c=1$ and the two lists match. Since all entries of each list have the same isometry type,
\[
             V_{z,t(y)}\iso V_{w,t(y)+s}\qquad\text{almost everywhere}.
\]
By \eqref{eq:sim} any one such equality implies $V_{z,0}\iso V_{w,s}$. Also $c=1$ fixes the scalar relating the two semifinite factor traces. Integrating on a finite positive measure set of the base with the rank-one cut now gives $a=e^s$.

We claim that $\Phi(\mathcal D_z)$ is unitarily conjugate to $\mathcal D_w$. In each fiber first move the image of the $(1,1)$ cut to the standard cut. Proposition~\ref{prop:fiber} then gives unitary conjugacy of the probability Cartans there. Denote a fiber map by $\phi$ and use $e_{ij}$ for the standard matrix units on both sides. If the combined corner move is implemented by $v$, with $v^*v=\phi(e_{11})$ and $vv^*=e_{11}$, then
\[
                        \sum_{j\ge1} e_{j1}v\phi(e_{1j})
\]
is a unitary conjugating the full fiber Cartans (here the matrix indices start at one). The sum converges strongly by orthogonality. The resulting unitaries can be selected measurably over the completed base. Indeed in fixed separable Hilbert space models the conditions on a unitary to belong to the target algebra and to conjugate the two Cartans are Borel. For the latter, test both inclusions on countable strong-star dense sections of the unit balls using the strong-star metric on bounded sets. Such sections are obtained from the measurable generators by Kaplansky density. Apply Jankov--von Neumann and integrate to get a unitary in $C_w$.

\subsection{Finite restrictions}
We will use the following elementary matching observation. In an ergodic countable measure preserving orbit relation, any two sets of the same finite mass can be matched by a measure isomorphism moving points within their orbits. Enumerate the group, matching at each step all still unmatched points of the first set whose image is still available in the second. If the remainders had positive mass some translate of one would meet the other in positive mass, contrary to the construction.

Choose a subset $U\subset Y$ of mass one and restrict $\EE_z$ to the part above $U$. Write $\Rel_z$ for the restriction and $M_z=L(\Rel_z)$. The part above a set of mass $a$ represents $\Rel_z^a$. Indeed we may partition the infinite base into sets of mass one and use the matching observation in the infinite relation to identify the whole space with the stabilization. The same applies to the Cartan inclusion and its untwisted algebra by using the partial isometries of the matching maps.

An isomorphism $M_z\cong M_w^a$ extends by matrix units to an isomorphism $Q_z\to Q_w$ of scale $a$, by partitioning on the two sides into copies of the respective cuts. Our upper bound therefore applies. Conversely Lemma~\ref{lem:lift} acts on $\EE_z$ at every scale on the right of \eqref{eq:scales}. Restriction gives an isomorphism $\Rel_z\cong\Rel_w^a$, which induces $M_z\cong M_w^a$ for the untwisted algebras. This proves \eqref{eq:scales}.

For an isomorphism of any two finite corners cut in the Cartans, take such an extension and conjugate the stabilized Cartans by a unitary as above. The moved image of the source cut and the intended target cut are now equal-trace projections in the target Cartan. A partial isometry from the matching observation carries the former onto the latter and matches their Cartans. Composing with the conjugating unitary restricted to the intended target cut gives a unitary in that corner. This proves the Cartan assertion for the original isomorphism.

\section{A single group on all finite sections}\label{sec:compression}

The group $\Omega$ of \eqref{eq:omega} acts freely in infinite measure. To get the same acting group on every finite section we must control the action of the return maps on the kernel of $\Omega\to\Lambda$. The choice of the lists in \eqref{eq:orbitlist} gives the two parts of the kernel identical index actions.

In the notation of \eqref{eq:deprez} one has
\[
                 N=\mathop{*}_{\Sigma,\ h\in\Lambda}(G_0)_h,
                 \qquad (G_0)_h=hG_0h^{-1}.
\]
This is the free product of copies of $G_0$ with the common subgroup $\Sigma$ identified. Indeed, adjoining $\Lambda$ acting by left translation of the copies yields exactly the presentation of $\Gamma$, since it centralizes the common $\Sigma$. Write $N(I)$ for the corresponding amalgam indexed by $I$. The group we use on finite sections is
\begin{equation}\label{eq:Delta}
                I_*=\Z\times\N,\qquad
                \Delta=(K(I_*)\times N(I_*))\rtimes\Z ,
\end{equation}
where $1$ shifts both index sets by $(m,n)\mapsto(m+1,n)$. It fixes $K_1$, $\zeta$, and the common copy of $\Sigma$. This presentation uses only the fixed choices in \eqref{eq:deprez}.

Let $U\subset Y$ have positive finite mass. On $U$ the restriction of the $\Lambda$-orbit relation is generated by a free pmp transformation $T_U$ for the normalized measure. Here is a direct construction. Exhaust $\Lambda$ by increasing finite subgroups and restrict their orbit relations to $U$. The increasing union is ergodic and has infinite classes almost everywhere. Otherwise ergodicity would give a finite class size almost everywhere, impossible for an ergodic finite relation on a nonatomic space by a measurable choice of representatives. Order each successive finite class by concatenating the orders of its previous subclasses, using a fixed Borel order on representatives. The successor and predecessor maps, where already defined, are preserved. At each stage the relative mass of last points is the integral of the reciprocal class size, since all partial orbit maps preserve measure. This tends to zero, and likewise for first points. The limiting successor is an automorphism modulo null sets. Each finite class remains an interval, so the successor generates the union, with infinite orbits.

Partition $Y$ into sets $U_n$ of mass $\eta(U)$, $U_0=U$. Choose partial $\Lambda$-orbit maps $F_n:U\to U_n$ by the matching observation, with $F_0=\id$. For almost every $y\in U$ the rule
\begin{equation}\label{eq:enumeration}
                 \iota_y(m,n)^{-1}y=F_n(T_U^{-m}y)
\end{equation}
defines a bijection $\iota_y:I_*\to\Lambda$. Indeed $T_U^{-m}y$ lists the orbit inside $U$ once and $F_n$ maps this list bijectively onto the part in $U_n$. Freeness of $\Lambda$ gives unique indices. All the maps are measurable by countability. Write $T_Uy=\lambda(y)y$ with $\lambda(y)\in\Lambda$. It follows directly from \eqref{eq:enumeration} that
\begin{equation}\label{eq:shift}
                 \iota_{T_Uy}(m+1,n)=\lambda(y)\iota_y(m,n).
\end{equation}

On the part of $X_0\times Z_z^*$ above $U$, let $K(I_*)\times N(I_*)$ act above each $y$ through the identification with $K(\Lambda)\times N(\Lambda)$ given by $\iota_y$. Let $1\in\Z$ act by the element $\lambda(y)$ of the splitting $\Lambda\le\Omega$. This is a measure preserving automorphism by piecewise application of the original action and invertibility on the base. Equation \eqref{eq:shift} gives precisely the conjugation relation in \eqref{eq:Delta}. An element with nonzero $\Z$ component moves the base almost everywhere. The kernel action is free by freeness of $\Omega$ and injectivity of each identification. For any arrow of the restricted relation, a power of the generator first reaches the desired base point. The discrepancy is an element of the kernel since $\Lambda$ acts freely. This proves equality of orbit relations and hence ergodicity.

Finally the set $U$ of mass one and all base choices in \eqref{eq:enumeration} can be fixed before varying $z$. The probability fibers have fixed product models by Section~\ref{sec:models}. For each group element the formulas involve Borel fields of transformations and countably many measurable pieces on the fixed base. After taking Borel versions, integrating the matrix coefficients on a countable generating algebra gives a Borel map to the space of pmp actions. A single probability identification with the unit interval suffices. The crossed products are Borel in their regular representations on the fixed space $L^2([0,1])\otimes\ell^2(\Delta)$, since they have Borel countable generating families of multiplication operators and group unitaries \cite[Section 2]{ST}. This finishes the proof of Theorem~\ref{th:transfer}.

\section{Which families of groups can be prescribed?}\label{sec:analytic}

We prove Theorem~\ref{th:hard} through a realization theorem for varying subgroups. The Borel structure on the parameter space will be fixed but the assignment of a subgroup need only have analytic membership.

\subsection{The analytic upper bound}
Fix $a>0$. For a free ergodic pmp action on the unit interval, compare the unit slice and a fixed slice of mass $a$ in $[0,1]\times\N$ with normalized measures. An isomorphism of these probability spaces is a witness for $a\in\F(\Rel)$ if it and its inverse send almost every arrow of the respective restricted relations into the other relation. Use all group elements and pairs of matrix indices for these tests, restricting their domains to points with both endpoints in the slice. The tests are Borel in the action and the isomorphism by integration of the corresponding indicators, using jointly Borel representatives as in Section~\ref{sec:models}. Existence of the witness is analytic.

For factors, work in the standard Borel space of $\II_1$ factors on a fixed separable infinite-dimensional Hilbert space with the Effros structure \cite{ST}. For an integer $n>a$, quantify over a projection $p\in M_n(M)$ of trace $a$ and test $M\cong pM_n(M)p$. To spell out the Borel tests, a normal tracial state can be witnessed by a positive trace-class operator of trace one testing traciality on a countable strong-star dense family in the unit ball. Such families can be chosen Borelly, by selection of weakly dense sections followed by rational convex combinations. For the latter step use equality of weak and strong-star closures of convex sets on bounded balls. The state is unique on $M$ and supplies the unnormalized matrix trace test. Membership of $p$ is a Borel condition on its entries. The corner is generated by compressing the matrix algebra's dense sections, so depends Borelly on the data. Isomorphism is analytic by \cite[Corollary 15]{ST}, or by unitary conjugacy after passing to representations of infinite multiplicity. This proves analyticity for the factor test and hence for its pullback to actions.

\begin{theorem}\label{th:family}
Let $G\le\R$ be a dense Polishable Borel subgroup and $G'\le\R$ a subgroup containing $G$ with $L=G'/G$ countable. Give $L$ the discrete topology and write $q:G'\to L$ for the quotient. Let $A_z\le L$ be subgroups indexed by a standard Borel space $Z$. The following are equivalent.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\{(z,l):l\in A_z\}$ is analytic.
\item A Borel family of free ergodic pmp actions of $\Delta$ realizes
\[
                \F(\Rel_z)=\F(M_z)=\exp\big(q^{-1}(A_z)\big).
\]
\end{enumerate}
\end{theorem}
\begin{proof}
Necessity follows from the upper bound by testing the exponential of one representative of each of the countably many cosets. For the converse we first encode membership as the existence of a compatible sequence, and then make its existence equivalent to isometry of two labels.

\smallskip\noindent
\emph{Compatible sequences.}
Choose trees $R_{z,l}\subseteq\N^{<\N}$ depending Borelly on $(z,l)$, each containing the root, such that $R_{z,l}$ has an infinite branch exactly when $l\in A_z$. This is the tree representation of analytic sets \cite[Section 27]{Kechris}. For fixed $z$, let $E_0=L$ and for $n\ge1$ let $E_n$ be the free abelian group on the pairs $(l,v)$ with $v$ at level $n-1$ of $R_{z,l}$. Send the basis element $(l,\varnothing)$ of $E_1$ to $l$ in $E_0$. From $E_{n+1}$ to $E_n$, $n\ge1$, send each basis element to the one indexed by its parent in the same tree. Denote all these homomorphisms by $p$. We claim
\begin{equation}\label{eq:inv}
   A_z=\{x_0:\exists (x_n)_{n\ge0},\ x_n\in E_n,\ 
                              p(x_{n+1})=x_n\text{ for all }n\}.
\end{equation}
A branch gives a compatible sequence of basis elements above each $l\in A_z$. Conversely a nonzero coefficient of $x_n$, $n\ge1$, is a sum of finitely many nonzero child coefficients and has at least one such child. Starting at each root with nonzero coefficient in $x_1$ therefore gives a branch. Consequently $x_0$ is an integer combination of elements of $A_z$, proving \eqref{eq:inv}.

\smallskip\noindent
\emph{From sequences to isometries.}
For $g\in L$, make a colored graph consisting of one copy for each $l\in L$ of the system of sets $E_n$ with the edges $v\sim p(v)$ between successive levels. Color vertices by copy and level, and add a binary color coordinate equal to one precisely at $g+l$ at level zero of copy $l$. Two such graphs for $g,g'$ are color-preservingly isomorphic exactly when $g'-g\in A_z$. In fact, translation at every level by a compatible lift of $g'-g$ gives such an isomorphism. Conversely in copy $-g$ the sequence of zero elements maps to a compatible lift of $g'-g$ because its level-zero vertex is marked.

Here is a direct Hilbertian realization $W_{z,g}$ of the graph. Assign distinct constants $c$ to the colors, in $(2,2.01)$ at level zero and $(2.05,2.1)$ at higher levels. For an orthonormal family indexed by the vertices and one new symbol $*$, take the origin and the vectors
\[
                     c(v)e_*+e_v+\tfrac14 e_{p(v)},
\]
omitting the last term at level zero. All distances between distinct nonzero vectors are less than $2$ and bounded away from zero, as the two nonconstant parts have nonnegative inner product and a basis coordinate differs by at least $3/4$. Thus the space is complete and the origin is distinguished by having all other points at distance greater than $2$. Norms recover the colors. Across consecutive levels, subtracting $c(v)c(w)$ from the inner product detects adjacency by the value $1/4$. Conversely any color-preserving isomorphism permutes the basis. Enumeration of finite integer combinations gives Borel codes. We have proved
\[
                    W_{z,g}\iso W_{z,g'}\quad\Longleftrightarrow\quad
                    g'-g\in A_z .
\]

\smallskip\noindent
\emph{From isometries to scales.}
Fix representatives $r_l$ in $G'$ of $l\in L$. Use the spaces of Lemma~\ref{lem:cosets} for $G$ and the operations of Section~\ref{sec:cosets}. For $(z,t)\in Z\times\R$ take the orthogonal union, after putting each block on the unit sphere, of the blocks
\[
                         [U_{t+r_l},W_{z,l}]\qquad(l\in L).
\]
The distance threshold $\sqrt2$ recovers the blocks. For parameters $(z,t)$ and $(w,t+s)$ the first coordinates require $s\in G'$ and force the matching $l\mapsto l-q(s)$. The remaining tests are
\[
                         W_{z,l}\iso W_{w,l-q(s)}\qquad(l\in L),
\]
independent of $t$. For $z=w$ they hold exactly when $q(s)\in A_z$. In particular \eqref{eq:dense} holds for any countable dense $D\le G$, and \eqref{eq:sim} holds across the whole family. Theorem~\ref{th:transfer} with $T=\R$ now proves the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:hard}]
Set $b=|\log a|>0$, $G=2b\,\Z[1/3]$ and $G'=G+b\Z$. Then $G$ is countable dense, $b\notin G$ and $[G':G]=2$. For any analytic set $E\subset Z$ take $A_z=L$ on $E$ and $A_z=\{0\}$ off $E$. The membership relation is analytic. Theorem~\ref{th:family} realizes $a$ in both fundamental groups exactly on $E$. This gives the lower bounds, with the two values $\exp G$ and $\exp G'$, and completes the proof.
\end{proof}

\end{document}